\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mesh patterns in random mesh patterns}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\file}[1]{\texttt{#1}}

\title[Mesh patterns in random mesh patterns]{Mesh patterns in random mesh patterns}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A mesh pattern is a permutation together with a set of shaded boxes in its diagram. Smith and Ulfarsson conjectured that
for every mesh pattern $m$ with at least one shaded box the probability that a random mesh pattern of length $n$ contains
$m$ tends to $0$. This is false for the pattern $21$ with its lower left box shaded: the probability is
$\frac12-\frac1{2n}$. We determine all mesh patterns for which the statement is true. The criterion counts points and
groups in a small graph that can be drawn by hand. In all other cases the probability stays away from $0$, and we decide
when it tends to $1$. The conjecture is true for all patterns of length $k$ with more than $k^2/4$ shaded boxes, and this
bound is sharp. For a single shaded box the limit is one of five numbers: $0$, $\frac12$, $0.711\dots$, $0.799\dots$ or $1$.
We also give two answers to a question of the same authors on shellable intervals in the poset of mesh patterns. Almost all
intervals with a top of length $n$ are Boolean lattices, because the bottom almost always has length $n$, too. But if the
bottom is a fixed pattern without shaded boxes, then almost no interval is shellable.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Mesh patterns}

Let $\sigma=\sigma_1\sigma_2\cdots\sigma_k$ be a permutation of $1,\dots,k$, written as a word. Its diagram consists of the
points $(t,\sigma_t)$ in the square $[0,k+1]^2$. The vertical and horizontal lines through the points cut the square into
$(k+1)^2$ boxes. The box $(i,j)$, where $0\le i,j\le k$, has the lower left corner $(i,j)$. A \emph{mesh pattern} of length
$k$ is a pair $(\sigma,S)$, where $S$ is a set of boxes, which are called \emph{shaded}. Mesh patterns were introduced by
Br\"and\'en and Claesson \cite{BC}.

Let $\pi$ be a permutation of $1,\dots,n$. An \emph{occurrence} of $\sigma$ in $\pi$ consists of positions $x_1<\dots<x_k$
and values $y_1<\dots<y_k$ such that $(x_t,y_{\sigma_t})$ is a point of $\pi$ for $t=1,\dots,k$. We put $x_0=y_0=0$ and
$x_{k+1}=y_{k+1}=n+1$. For a box $(i,j)$ of $\sigma$ the \emph{area} $R(i,j)$ of the occurrence is the rectangle
$[x_i,x_{i+1}]\times[y_j,y_{j+1}]$. It consists of the boxes $(a,b)$ of $\pi$ with $x_i\le a<x_{i+1}$ and
$y_j\le b<y_{j+1}$. A mesh pattern $(\pi,P)$ \emph{contains} $(\sigma,S)$ if there is an occurrence of $\sigma$ in $\pi$
such that for every $(i,j)\in S$ all boxes of $R(i,j)$ belong to $P$ and no point of $\pi$ lies in the interior of
$R(i,j)$. We write $(\sigma,S)\le(\pi,P)$ for this relation of Tannock and Ulfarsson \cite{TU}. It is a partial order, and
Smith and Ulfarsson \cite{SU} studied the poset of all mesh patterns.

A \emph{random mesh pattern} of length $n$ is chosen uniformly from the $n!\,2^{(n+1)^2}$ mesh patterns of length $n$. So
$\pi$ is a uniformly random permutation, every box is shaded with probability $\frac12$, and all these choices are
independent. Let $p_n(m)$ be the probability that a random mesh pattern of length $n$ contains the mesh pattern $m$. If no
box of $m$ is shaded, then $p_n(m)\to1$, as is well known. Smith and Ulfarsson proved that $p_n(m)\to0$ for the four
patterns of length $1$ with one shaded box \cite[Lemma 3.8]{SU}, and they conjectured that shaded boxes always have this
effect. (Numbers in \cite{SU} refer to the arXiv version. The journal version was not accessible to us.)

\begin{conjecture}[Smith and Ulfarsson {\cite[Conjecture 3.10]{SU}}]\label{conj}
If $m$ is a mesh pattern with at least one shaded box, then $p_n(m)\to0$ as $n\to\infty$.
\end{conjecture}

\subsection{A counterexample}

\begin{theorem}\label{thm:counter}
Let $m$ be the pattern $21$ in which only the box $(0,0)$ is shaded. Then $p_n(m)=\frac12-\frac1{2n}$ for all $n\ge1$.
So Conjecture~\ref{conj} is false.
\end{theorem}

\begin{proof}
The area $R(0,0)$ of every occurrence contains the box $(0,0)$ of $(\pi,P)$, so $m$ can only be contained if $(0,0)\in P$.
Let $(0,0)\in P$. If $\pi_1\ne1$, then the point with position $1$ and the point with value $1$ form an occurrence of $21$,
and its area $R(0,0)$ is the box $(0,0)$ alone. So $m$ is contained, see Figure~\ref{fig:counter}. If $\pi_1=1$, then the point
$(1,1)$ belongs to no occurrence of $21$. So it lies in the interior of the area $R(0,0)$ of every occurrence, and $m$ is not
contained. Hence $p_n(m)=\frac12(1-\frac1n)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.43]
  \begin{scope}[yshift=0.86cm]
  \fill[black!22] (0,0) rectangle (1,1);
  \foreach \x in {1,2} {\draw (\x,0)--(\x,3) (0,\x)--(3,\x);}
  \foreach \x/\y in {1/2,2/1} {\fill (\x,\y) circle (4pt);}
  \end{scope}
  \begin{scope}[xshift=4cm]
  \foreach \a/\b in {0/0,0/2,0/3,0/6,1/1,1/2,1/5,2/0,2/3,2/4,2/6,3/1,3/4,3/5,4/0,4/2,4/3,4/6,5/1,5/3,5/5,6/0,6/2,6/4,6/5}
    {\fill[black!22] (\a,\b) rectangle ++(1,1);}
  \foreach \x in {1,...,6} {\draw (\x,0)--(\x,7) (0,\x)--(7,\x);}
  \foreach \x/\y in {1/4,2/2,3/6,4/1,5/5,6/3} {\fill (\x,\y) circle (4pt);}
  \foreach \x/\y in {1/4,4/1} {\draw[thick] (\x,\y) circle (9pt);}
  \end{scope}
\end{tikzpicture}
\caption{Left: the mesh pattern $m$ of Theorem~\ref{thm:counter}. Right: a mesh pattern that contains it. The circled points
form an occurrence, and its area $R(0,0)$ is a single box.}
\label{fig:counter}
\end{figure}

\subsection{All patterns}

Let $m=(\sigma,S)$ be a mesh pattern of length $k\ge1$. The box $(i,j)$ lies in \emph{column} $i$ and \emph{row} $j$. We
call a column or a row \emph{marked} if it contains a shaded box. Write down the positions $1,2,\dots,k$ and put a bar
between $i$ and $i+1$ whenever column $i$ is not marked. The bars separate the \emph{position groups}. The group of the
position $1$ is \emph{tied} to the border if column $0$ is marked, and the group of the position $k$ is tied if column $k$ is
marked. All other groups are \emph{free}. The rows cut the values $1,\dots,k$ into free and tied \emph{value groups} in the
same way.

Let $G(S)$ be the graph with all these groups as vertices and with one edge for every point of $\sigma$: the point
$(t,\sigma_t)$ joins the group of the position $t$ with the group of the value $\sigma_t$. Two groups can be joined by
several edges. The \emph{excess} of a component of $G(S)$ is the number of its points (edges) minus the number of its free
groups. It is at least $-1$, because a connected graph with $v$ vertices has at least $v-1$ edges, and it is $-1$ exactly for
the trees without tied groups. A marked column belongs to the component with the positions next to it, and a marked row to the
component with the values next to it.

The idea is this. In a random mesh pattern long rows of boxes are almost never completely shaded. So if column $i$ is
marked, then $x_i$ and $x_{i+1}$ have to be close together. A free group can be in about $n$ places, a tied group is near
the border, and every point costs a factor $1/n$. So one expects about $n^{-e}$ good places for a component of excess $e$.

\begin{theorem}\label{thm:main}
Let $m=(\sigma,S)$ be a mesh pattern of length $k\ge1$.

\textup{(a)} If some component of $G(S)$ has positive excess, then $p_n(m)=O((\log n)^{2k}/n)$, so $p_n(m)\to0$.

Now suppose that no component has positive excess. Remove from $S$ all boxes whose column or row belongs to a component of
excess $-1$. Form the graph again for the boxes that are left, and repeat this until no box is removed any more.

\textup{(b)} If some boxes are left, then $c\le p_n(m)\le C$ for all large $n$ with constants $0<c<C<1$.

\textup{(c)} If no box is left, then $p_n(m)\to1$.
\end{theorem}

So Conjecture~\ref{conj} is true exactly for the patterns in (a). Often one does not need the graph.

\begin{corollary}\label{cor:count}
Let $m=(\sigma,S)$ be a mesh pattern of length $k$ with $r\ge1$ marked columns and $s\ge1$ marked rows. If $r+s>k$, then some
component of $G(S)$ has positive excess, so $p_n(m)\to0$. In particular, this is true if $|S|>k^2/4$. Conversely, for every
permutation $\sigma$ of length $k\ge2$ there is a set $S$ of $\lfloor k^2/4\rfloor$ boxes such that $p_n(\sigma,S)$ does not
tend to $0$.
\end{corollary}

\begin{proof}
If $r=k+1$, then all positions form one tied group, and $G(S)$ is connected. It has at most $k-1$ free value groups, because
a row is marked. So the excess is positive. The same holds if $s=k+1$. If $r,s\le k$, then there are $k-r$ free position
groups, since a marked column either joins two groups or ties a free group, and $k-s$ free value groups. So the sum of all
excesses is $k-(k-r)-(k-s)=r+s-k$. If this is positive, then so is one of the excesses, and we use Theorem~\ref{thm:main}(a).
The second statement follows from $|S|\le rs\le(r+s)^2/4$.

For the last one let $S$ consist of all boxes in the columns $1,3,\dots,k-1$ and the rows $1,3,\dots,k-1$ if $k$ is even, and
of all boxes in the columns $1,3,\dots,k-2$ and the rows $0,2,\dots,k-1$ if $k$ is odd. If $k$ is even, then all groups are
free and have two elements, so all components are cycles. If $k$ is odd, the same is true except for the free group of the
position $k$ and the tied group of the value $1$, which have one element and are the ends of a path. So all excesses are $0$.
\end{proof}

For $k=1$ this is \cite[Lemma 3.8]{SU}. If $k$ is large, then almost every mesh pattern of length $k$ has a shaded box in every
column. So the conjecture is true for almost all $m$. The exceptions are rare for small $k$, too. They are $14$ of the $1022$ mesh
patterns of length $2$ with a shaded box, all in case (b), then $256$ in case (b) and $32$ in case (c) of the $393210$ of length $3$,
and $12896$ and $876$ of the $805306344$ of length $4$.

\subsection{Examples}

Let $\sigma=2413$. If $(1,1)$ and $(3,3)$ are shaded, then the groups are $12\,|\,34$ for the positions and for the values,
all of them are free, and $G(S)$ is a cycle, see Figure~\ref{fig:graph}. The excess is $4-4=0$, no box is removed, and we are
in case (b). If only $(1,1)$ is shaded, then the groups are $12\,|\,3\,|\,4$ for the positions and for the values. The points
$1,2,3$ have $4$ free groups and the point $4$ has $2$, so both excesses are $-1$, the box is removed, and $p_n(m)\to1$. If $(1,1)$,
$(2,2)$ and $(3,3)$ are shaded, then $3+3>4$ and $p_n(m)\to0$. So each box is harmless alone, but all three
together are not.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.47,g/.style={draw,inner sep=4pt,font=\footnotesize},n/.style={font=\footnotesize}]
  \foreach \a/\b in {1/1,3/3} {\fill[black!22] (\a,\b) rectangle ++(1,1);}
  \foreach \x in {1,...,4} {\draw (\x,0)--(\x,5) (0,\x)--(5,\x);}
  \foreach \x/\y in {1/2,2/4,3/1,4/3} {\fill (\x,\y) circle (4pt);}
  \node[g] (p) at (10,4.2) {positions 1, 2};
  \node[g] (q) at (17,4.2) {positions 3, 4};
  \node[g] (u) at (10,0.8) {values 1, 2};
  \node[g] (v) at (17,0.8) {values 3, 4};
  \draw (p) -- node[n,left] {1} (u);
  \draw (p) -- node[n,pos=0.25,above right] {2} (v);
  \draw (q) -- node[n,pos=0.25,above left] {3} (u);
  \draw (q) -- node[n,right] {4} (v);
\end{tikzpicture}
\caption{The pattern $2413$ with the shaded boxes $(1,1)$ and $(3,3)$, and its graph $G(S)$. The number at an edge is the
position of the point.}
\label{fig:graph}
\end{figure}

The repetition is necessary. Let $\sigma=13245$ and let $(0,4)$ and $(2,1)$ be shaded. One component has the points $1,2,3$ and
three free groups, and the position $1$ is tied. The points $4$ and $5$ form a component of excess $-1$ with row $4$, so $(0,4)$ is
removed. Now the position $1$ is free, the first component has excess $-1$, too, and $(2,1)$ is removed in the second round. So
$p_n(m)\to1$.

\subsection{One shaded box}

In this case there is always a limit, and we know it, see Figure~\ref{fig:limits}.

\begin{theorem}\label{thm:one}
Let $m=(\sigma,\{(i,j)\})$ have length $k\ge1$, and let $\nu$ be the number of points of $\sigma$ on the lines that bound the
box $(i,j)$, that is, with position $i$ or $i+1$ or with value $j$ or $j+1$. Then $p_n(m)$ converges.

\textup{(i)} For a box in a corner the limit is $0$ if $\nu=1$ and $\frac12$ if $\nu=2$.

\textup{(ii)} For the other boxes at the border it is $\beta=1-\prod_{a\ge1}(1-2^{-a})=0.71121\dots$ if $\nu=2$ and $1$ if
$\nu=3$.

\textup{(iii)} For all other boxes it is $\gamma=1-\exp\bigl(-\sum_{a\ge1}\frac1{2^a-1}\bigr)=0.79945\dots$ if $\nu=2$ and
$1$ if $\nu\ge3$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.85cm,y=0.58cm,font=\footnotesize]
  \begin{scope}[yshift=0.58cm]
  \draw (1,0)--(1,2) (0,1)--(2,1); \fill (1,1) circle (2.2pt);
  \foreach \i/\j in {0/0,0/1,1/0,1/1} {\node at (\i+0.5,\j+0.5) {$0$};}
  \end{scope}
  \begin{scope}[xshift=2.9cm,yshift=0.29cm]
  \foreach \x in {1,2} {\draw (\x,0)--(\x,3) (0,\x)--(3,\x); \fill (\x,\x) circle (2.2pt);}
  \foreach \i/\j/\w in {0/0/0,1/0/\beta,2/0/\frac12,0/1/\beta,1/1/\gamma,2/1/\beta,0/2/\frac12,1/2/\beta,2/2/0}
    {\node at (\i+0.5,\j+0.5) {$\w$};}
  \end{scope}
  \begin{scope}[xshift=6.65cm,yshift=0.29cm]
  \foreach \x in {1,2} {\draw (\x,0)--(\x,3) (0,\x)--(3,\x); \fill (\x,3-\x) circle (2.2pt);}
  \foreach \i/\j/\w in {0/0/\frac12,1/0/\beta,2/0/0,0/1/\beta,1/1/\gamma,2/1/\beta,0/2/0,1/2/\beta,2/2/\frac12}
    {\node at (\i+0.5,\j+0.5) {$\w$};}
  \end{scope}
  \begin{scope}[xshift=10.4cm]
  \foreach \x in {1,2,3} {\draw (\x,0)--(\x,4) (0,\x)--(4,\x);}
  \foreach \x/\y in {1/1,2/3,3/2} {\fill (\x,\y) circle (2.2pt);}
  \foreach \i/\j/\w in {0/0/0,1/0/\beta,2/0/1,3/0/\frac12,0/1/\beta,1/1/1,2/1/1,3/1/\beta,0/2/1,1/2/1,2/2/\gamma,3/2/\beta,
    0/3/\frac12,1/3/\beta,2/3/\beta,3/3/\frac12} {\node at (\i+0.5,\j+0.5) {$\w$};}
  \end{scope}
\end{tikzpicture}
\caption{The patterns $1$, $12$, $21$ and $132$. The number in a box is the limit of $p_n(m)$ if only this box is shaded.}
\label{fig:limits}
\end{figure}

\subsection{Intervals}

Let $[m,p]$ be the interval of all mesh patterns $q$ with $m\le q\le p$. Smith and Ulfarsson asked what
proportion of the intervals is shellable \cite[Question 5.6]{SU}. The answer depends on the meaning of proportion.

\begin{theorem}\label{thm:intervals}
\textup{(a)} Consider all pairs $m\le p$ of mesh patterns such that $p$ has length $n$. The proportion of the pairs in which $m$
has length $n$, too, is $1-O(n(5/9)^n)$. For these pairs $[m,p]$ is a Boolean lattice, so it is shellable and its M\"obius
function is $\pm1$.

\textup{(b)} Let $m$ be a mesh pattern without shaded boxes at the border such that $p_n(m)\to1$, for example any mesh pattern
without shaded boxes. Then the probability that a random mesh pattern $p$ of length $n$ contains $m$ and that $[m,p]$ is not
shellable tends to $1$.
\end{theorem}

Part (a) answers the question if all intervals with a top of length $n$ count the same, but for a trivial reason: almost
always $m$ and $p$ are the same permutation with different shadings, and \cite[Lemma 3.1]{SU} describes these intervals. The
question was motivated by a theorem of McNamara and Steingr\'imsson \cite[Section 4]{MS}: almost all intervals in the poset
of permutations are not shellable. There the bottom is fixed and the top is random. In this sense part (b) gives the opposite
answer for many patterns $m$. For the others the question remains open.

\subsection{Related results}

Govc and Smith \cite{GS} studied the probability that a random permutation contains a given mesh pattern, that is, the case in
which all boxes of the large pattern are shaded. They found limits strictly between $0$ and $1$, for example $\frac12$ and $1/k!$.
Conjecture~\ref{conj} is not treated there. We use first and second moments, as for small subgraphs of random graphs
\cite[Chapter 3]{JLR}, but in Theorem~\ref{thm:main}(c) with gaps of many orders of magnitude. For the poset of graphs under
induced subgraphs, a companion paper \cite{I} shows that almost all intervals are Boolean lattices, too.

\section{Proof of Theorem~\ref{thm:main}}

In this section $m=(\sigma,S)$ is a mesh pattern of length $k\ge1$. The \emph{size} of column $i$ in an occurrence is
$x_{i+1}-x_i$, and the size of row $j$ is $y_{j+1}-y_j$. A group contains the point $(t,\sigma_t)$, or the point $t$ for short,
if it contains the position $t$ or the value $\sigma_t$. For a set $T$ of points of $\sigma$ let $f_S(T)$ be the number of free
groups of $G(S)$ that contain a point of $T$.

\begin{lemma}\label{lem:hall}
Suppose that no component of $G(S)$ has positive excess.

\textup{(i)} For every set $T$ of points $|T|\le f_S(T)$, and $|T|<f_S(T)$ if $T$ meets a component of excess $-1$.

\textup{(ii)} If $S'\subseteq S$, then no component of $G(S')$ has positive excess.
\end{lemma}

\begin{proof}
(i) Let $X$ be a component that contains points of $T$. Start with these points and add the other points of $X$ one by one,
such that every new point has a group in common with an earlier one. Each step adds one point and at most one free group. So
the number of points minus the number of free groups that contain them does not decrease, and at the end it is the excess of
$X$. Now take the sum over all these components.

(ii) Every group of $G(S)$ is a union of groups of $G(S')$, and it is tied if one of them is tied. So
$f_S(T)\le f_{S'}(T)$ for every $T$. If $T$ is the set of points of a component of $G(S')$, then its excess is
$|T|-f_{S'}(T)\le|T|-f_S(T)\le0$.
\end{proof}

\subsection{Part (a)}

Let $z=3\log_2(n+1)$. The probability that at least $z$ consecutive boxes of a row or a column of $(\pi,P)$ are all shaded is
at most $2(n+1)^2\,2^{-z}=2/(n+1)$. Suppose that this does not happen and that $(\pi,P)$ contains $m$. If column $i$ is
marked, then $(i,j)\in S$ for some $j$, and $R(i,j)$ contains $x_{i+1}-x_i$ consecutive boxes of a row. So the sizes of all
marked columns are less than $z$, and the same is true for the marked rows. If all columns are marked, then the sum of their
sizes, $n+1$, is less than $(k+1)z$. This is impossible for large $n$. The same holds for rows. So let at least one column and
one row be not marked. Then no group is tied at both ends.

Let $X$ be a component with $e$ points and $f<e$ free groups. There are at most $n$ possibilities for the first element of a
free group and at most $z$ for the size of every marked column or row inside a group, and in tied groups we count from the
border. So there are at most $n^fz^{2e}$ choices for the places of the points of $X$, and for each of them the points belong
to $\pi$ with probability $(n-e)!/n!$. Hence
\[
  p_n(m)\le\frac2{n+1}+n^fz^{2e}\,\frac{(n-e)!}{n!}=O\Bigl(\frac{(\log n)^{2k}}n\Bigr).
\]

\subsection{The upper bound in (b)}

A mesh pattern that contains $(\sigma,S)$ also contains $(\sigma,S^*)$, where $S^*$ is the set of the boxes that are left. So
we can assume that $S=S^*$, and then all marked columns and rows belong to components of excess $0$. Let $e$ be the number of
points in these components. This is also the number of their free groups. The \emph{trace} of an occurrence consists of the
places of these $e$ points. It determines the areas $R(i,j)$ with $(i,j)\in S$. Let $d_i$ be the size of a marked column $i$ and
$d'_j$ the size of a marked row $j$. The number of boxes in these areas is
\[
  w=\sum_{(i,j)\in S}d_id'_j\ge\frac12\sum_{(i,j)\in S}(d_i+d'_j)\ge\frac12\Bigl(\sum_id_i+\sum_jd'_j\Bigr),
\]
where the last two sums run over the marked columns and rows. For given sizes there are at most $n^e$ traces, one place for
every free group, and the points of a trace belong to $\pi$ with probability $(n-e)!/n!\le2^en^{-e}$ if $n\ge2e$. Let
$M=\sum2^{-w}$, where the sum runs over all traces whose points belong to $\pi$. By Corollary~\ref{cor:count} there are at most $k$
marked columns and rows. So
\[
  \EE M\le2^e\Bigl(\sum_{d\ge1}2^{-d/2}\Bigr)^k=:C_0 .
\]
Fix $\pi$. For a trace whose points belong to $\pi$, its $w\ge1$ boxes are not all shaded with probability
$1-2^{-w}\ge4^{-2^{-w}}$, because $1-u\ge4^{-u}$ for $0\le u\le\frac12$. These events are decreasing in $P$. By the inequality of
Harris \cite{H} the probability that all of them happen is at least the product of their probabilities, which is at least
$4^{-M}$. If they all happen, then $m$ is not contained. With Jensen's inequality we get
$1-p_n(m)\ge\EE4^{-M}\ge4^{-\EE M}\ge4^{-C_0}$.

\subsection{Random placements}

For the lower bound in (b) and for (c) we use second moments. From now on no component of $G(S)$ has positive excess. By
Corollary~\ref{cor:count} some column and some row are not marked. Let $S=S_0\supset S_1\supset\dots\supset S_l$ be the sets of
boxes that appear in the procedure of Theorem~\ref{thm:main}, where $S_l$ is the last one. By Lemma~\ref{lem:hall}(ii) all
excesses in the graphs $G(S_q)$ are $0$ or $-1$. We call the groups of $G(S_q)$ \emph{$q$-groups}. The \emph{level} of a marked
column or row is the largest $q$ such that $S_q$ contains a box in it. Let $M_0\ge M_1\ge\dots\ge M_l$ be positive integers,
to be chosen later. Constants in $O(\dots)$ may depend on $m$ and on the $M_q$.

A \emph{placement} $h$ consists of a size in $\{1,\dots,M_q\}$ for every marked column and row of level $q$, and of a place for
the first element of every free group of $G(S)$. For the $u$-th of $A$ position groups, counted from the left, this place has to be
between $\frac{un}{A+1}$ and $\frac{(u+1/2)n}{A+1}$, and similarly for value groups. This determines positions $x_1,\dots,x_k$
and values $y_1,\dots,y_k$: inside a group they are given by the sizes, and in a tied group we count from the border. If $n$ is
large, then $x_1<\dots<x_k$ and $y_1<\dots<y_k$. Let $H$ be the set of all placements, and let $R_h$ be the union of the areas
$R_h(i,j)$ of $h$ with $(i,j)\in S$. Let $A_h$ be the event that all points $(x_t,y_{\sigma_t})$ belong to $\pi$, that no point of
$\pi$ lies in the interior of one of these areas, and that all boxes of $R_h$ are shaded. If $A_h$ happens, then $m$ is contained.
The $k$ points belong to $\pi$ with probability $(n-k)!/n!$, and then a point lies in one of boundedly many other places with
probability $O(\frac1n)$. So $\PP(A_h)=(1+O(\frac1n))\,n^{-k}\,2^{-|R_h|}$, and
\[
  N=\sum_{h\in H}2^{|R_h|}\,\mathbf 1_{A_h}\qquad\text{has the mean}\qquad \EE N=\bigl(1+O(\tfrac1n)\bigr)|H|n^{-k}.
\]
For two placements $h,h'$ let $U$ be the set of the points $t$ of $\sigma$ such that $(x_t,y_{\sigma_t})$ in $h$ is also a
point of $h'$. The event $A_h\cap A_{h'}$ needs $2k-|U|$ points of $\pi$ and $|R_h\cup R_{h'}|$ shaded boxes. So
\begin{equation}\label{eq:ratio}
  \frac{\EE N^2}{(\EE N)^2}\le\bigl(1+O(\tfrac1n)\bigr)\,\EE\bigl(n^{|U|}\,2^{|R_h\cap R_{h'}|}\bigr),
\end{equation}
where on the right $h$ and $h'$ are chosen from $H$ independently and uniformly at random. So all sizes and all places of first
elements are independent and uniformly distributed.

The \emph{span} of a $q$-group in a placement is the smallest interval that contains its positions (or values), and also the
border if the group is tied in $G(S_q)$. Its length is at most $kM_q$, because the columns (rows) inside it have level at least
$q$. A free $q$-group is \emph{hit} by $h'$ in $h$ if its span in $h$ meets the span in $h'$ of some $q$-group of the same kind
(positions or values).

\begin{lemma}\label{lem:hit}
Let $V$ be a set of free $q$-groups, and $a(V)$ the number of free groups of $G(S)$ that contain one of them. For
fixed $h'$, random $h$ and large $n$ the probability that all members of $V$ are hit is at most
\[
  \Bigl(\frac{CM_q}n\Bigr)^{a(V)}\Bigl(\frac{CM_q}{M_{q-1}}\Bigr)^{|V|-a(V)},
\]
where $C$ depends only on $k$. If $q=0$, then $a(V)=|V|$, and there is no second factor.
\end{lemma}

\begin{proof}
There are at most $k$ spans of $q$-groups of one kind in $h'$, so a $q$-group with given sizes inside is hit in at most
$3k^2M_q$ of its possible places. Let $E$ be a group of $G(S)$ that contains members of $V$ and is free or tied on the left. Go
through these members from left to right. If $E$ is free, then the place of the first one is determined by the sizes and the
first element of $E$, which has more than $n/(3k+3)$ possible places. For every other member $D$ the column just before
$D$ is marked by $S$ but not by $S_q$, since otherwise $D$ would be larger or tied. So its level is less than $q$, and its size has
at least $M_{q-1}$ possible values. It is independent of everything to the left, and together with this and the sizes inside
$D$ it determines the place of $D$. If $E$ is tied on the right, go from right to left. No group is tied at both ends, and
values are treated in the same way. Multiply all these probabilities.
\end{proof}

\begin{lemma}\label{lem:points}
Let $V$ be the set of all free $q$-groups that are hit by $h'$ in $h$. Then $|U|\le a(V)$. If $V$ contains a group from a
component of $G(S_q)$ of excess $-1$, then also $|U|\le|V|-1$.
\end{lemma}

\begin{proof}
If $t\in U$, then the position group and the value group of $t$ in $G(S_q)$ are hit or tied. So every free $q$-group that
contains a point of $U$ belongs to $V$. A free group of $G(S)$ that contains a point $t\in U$ contains a $q$-group with this
point, which is also free. By Lemma~\ref{lem:hall}(i) $|U|\le f_S(U)\le a(V)$ and $|U|\le f_{S_q}(U)\le|V|$. If
$|U|=|V|$, then all groups in $V$ contain points of $U$, and by Lemma~\ref{lem:hall}(i) no point of $U$ lies in a component of
$G(S_q)$ of excess $-1$. So $V$ contains no group from such a component.
\end{proof}

\begin{lemma}\label{lem:boxes}
Suppose that for every $p<q$ no free $p$-group from a component of $G(S_p)$ of excess $-1$ is hit, neither by $h'$ in $h$ nor by
$h$ in $h'$. Then $|R_h\cap R_{h'}|\le k^2M_q^2$, and $R_h\cap R_{h'}$ is empty if $S_q$ is empty.
\end{lemma}

\begin{proof}
Let $(a,b)$ be a box in $R_h(i,j)\cap R_{h'}(i',j')$, where $(i,j),(i',j')\in S$. If both boxes belong to $S_q$, then
$(a,b)$ is one of the at most $|S|M_q^2$ boxes in the areas $R_h(i,j)$ with $(i,j)\in S_q$. Otherwise let $p<q$ be the
largest index such that both belong to $S_p$. By symmetry we can assume that $(i,j)\notin S_{p+1}$ and that column $i$ belongs to a
component of $G(S_p)$ of excess $-1$. Its $p$-group $D$ is free, so it contains the positions $i$ and $i+1$, and $a$ lies in
the span of $D$ in $h$. In the same way $a$ lies in the span in $h'$ of the $p$-group that belongs to column $i'$. So
$D$ is hit by $h'$ in $h$, a contradiction.
\end{proof}

\subsection{The lower bound in (b)}

Let all $M_q$ be $1$, so $|R_h|=|S|$. We sum over the set $V$ of the free groups of $G(S)$ that are hit by $h'$ in $h$. By
Lemmas~\ref{lem:hit} and~\ref{lem:points} for $q=0$, the right side of \eqref{eq:ratio} is at most
$(1+O(\frac1n))\,2^{|S|}\sum_Vn^{|V|}(C/n)^{|V|}=O(1)$. By the inequality of Cauchy and Schwarz
$p_n(m)\ge\PP(N>0)\ge(\EE N)^2/\EE N^2$, and this is larger than a positive constant.

\subsection{Part (c)}

Now $S_l=\emptyset$. For a pair $(h,h')$ let $q\le l$ be the smallest index such that a free $q$-group from a component of
$G(S_q)$ of excess $-1$ is hit, by $h'$ in $h$ or by $h$ in $h'$. If there is no such $q$, then $R_h\cap R_{h'}$ is empty by
Lemma~\ref{lem:boxes}. Also $U$ is empty, because all components of $G(S_l)=G(\emptyset)$ consist of one point and two free
groups, and the groups of a point in $U$ would be hit. So these pairs contribute at most $1$ to the expectation in
\eqref{eq:ratio}. For the pairs with a given $q$ we use Lemma~\ref{lem:boxes} for the boxes and Lemmas~\ref{lem:hit}
and~\ref{lem:points} for the set $V$ of the free $q$-groups that are hit. Their contribution is at most
\[
  2\cdot2^{k^2M_q^2}\sum_Vn^{\min(a(V),|V|-1)}\Bigl(\frac{CM_q}n\Bigr)^{a(V)}\Bigl(\frac{CM_q}{M_{q-1}}\Bigr)^{|V|-a(V)},
\]
where $V$ runs through the sets of free $q$-groups that contain a group from a component of excess $-1$, and the factor $2$ stands
for $h'$ in $h$ and $h$ in $h'$. If $|V|=a(V)$, then the summand is at most
$(CM_q)^{2k}/n$. If $|V|>a(V)$, then $q\ge1$ and the summand is at most $(CM_q)^{2k}/M_{q-1}$. So the contribution is at most
$K_q/n$ for $q=0$ and at most $K_q(\frac1n+\frac1{M_{q-1}})$ for $q\ge1$, where $K_q$ depends only on $k$ and $M_q$.

Let $\varepsilon>0$. Choose $M_l=1$ and then $M_{l-1},M_{l-2},\dots,M_0$ one after the other, such that $M_{q-1}\ge M_q$ and
$K_q/M_{q-1}\le\varepsilon$. By \eqref{eq:ratio} the upper limit of $\EE N^2/(\EE N)^2$ is at most $1+l\varepsilon$. By Chebyshev's
inequality $1-p_n(m)\le\PP(N=0)\le\EE N^2/(\EE N)^2-1$, so the upper limit of $1-p_n(m)$ is at most $l\varepsilon$. Here $l\le|S|$, and
$\varepsilon$ was arbitrary. This completes the proof of Theorem~\ref{thm:main}.

\section{Proof of Theorem~\ref{thm:one}}

Only column $i$ and row $j$ are marked. For a corner box with $\nu=1$ the point on the two lines has two tied groups, so the
excess is $1$. If $\nu=3$ for another box at the border, say in column $0$, then row $j$ belongs to a component with two points and
three free groups. If $\nu\ge3$ for any other box, then no group is tied and the groups $\{i,i+1\}$ and $\{j,j+1\}$ have at most one
point in common, so all excesses are $-1$. In these cases Theorem~\ref{thm:main} gives the limits $0$, $1$ and $1$.

Let $\nu=2$. By symmetry we can assume that the box is $(0,0)$, or that it is $(0,j)$ with $1\le j\le k-1$ and $\sigma_1=j$, or that
$1\le i,j\le k-1$, $\sigma_i=j$ and $\sigma_{i+1}=j+1$. A \emph{partial occurrence} consists of two points of $\pi$ for the two
points on the lines, in the right order, such that all boxes of $R(i,j)$, which they determine, are shaded and no point of $\pi$ lies
inside. If $m$ is contained, then there is a partial occurrence. For the other direction let $Q_M$ be the probability that there is
a partial occurrence in which column $i$ and row $j$ have sizes at most $M$. We claim that $p_n(m)\ge Q_M-o(1)$ for fixed $M$.
The expected number of these partial occurrences is bounded, because the excesses have the sum $0$. Let $\delta>0$. Those in which
another gap between the two points or between a point and the border is smaller than $\delta n$ have expected number at most
$C_M\delta$. In all others, each of the other $k-2$ points of $\sigma$ can be chosen in a given square whose side has order $n$. The
number of points of $\pi$ in this square has a mean of order $n$ and a variance of at most this order. So the square is empty with
probability $O(\frac1n)$, and the expected number of these partial occurrences that cannot be completed is $o(1)$. Let first
$n\to\infty$ and then $\delta\to0$.

(i) The box $(0,0)$ belongs to every area $R(0,0)$, so $p_n(m)\le\frac12$. If it is shaded and $\pi_1\ne1$, then the points with
position $1$ and with value $1$ are a partial occurrence. So $Q_1\ge\frac12(1-\frac1n)$.

(ii) Let $D_a$ be the event that the $a$ boxes $(0,\pi_a),\dots,(a-1,\pi_a)$ are shaded. A partial occurrence with $x_1=a$ needs
$D_a$. For different $a$ these boxes are in different rows. So
\[
  p_n(m)\le\PP(D_1\cup\dots\cup D_n)=1-\prod_{a=1}^n(1-2^{-a})\le\beta .
\]
If $D_a$ happens and the value $\pi_a+1$ is to the right of the position $a$, then there is a partial occurrence with $x_1=a$ and
$y_{j+1}=y_j+1$. For fixed $M$ this condition on $\pi$ holds for all $a\le M$ with probability $1-O(\frac1n)$. So
$Q_M\ge1-\prod_{a\le M}(1-2^{-a})-O(\frac1n)$, and this is close to $\beta$ if $M$ and $n$ are large.

(iii) This part follows the classical argument of Wolfowitz \cite{Wo} and Kaplansky \cite{Ka} (quoted from \cite{Br}) for
neighboring elements of a random permutation with consecutive values, whose number has a Poisson distribution in the limit. We
call two points $(x,y)$ and $(x+a,y+b)$ of $\pi$ with $a,b\ge1$ a \emph{good pair} if the $ab$ boxes between them are
shaded. The expected number of good pairs with given $a$ and $b$ is $\frac{(n-a)(n-b)}{n(n-1)}2^{-ab}\le2^{-ab}$. Let $Z$ be the
number of good pairs with $a,b\le M$, and $\lambda_M=\sum_{a,b\le M}2^{-ab}$. The factorial moment $\EE(Z(Z-1)\cdots(Z-r+1))$ is the
expected number of $r$-tuples of different pairs of this kind. The tuples in which the intervals $[x,x+a]$ are disjoint and the
intervals $[y,y+b]$ are disjoint contribute $\lambda_M^r+o(1)$. For any other tuple let $g$ be the number of components of the union
of the intervals $[x,x+a]$ plus this number for the intervals $[y,y+b]$, and let $u$ be the number of different points. The graph
with these $g$ components as vertices and the $u$ points as edges has a double edge for every pair. So each of its components has at
least as many edges as vertices, and one that contains two different pairs has more. There is such a component, because two of the
intervals meet. Hence $u>g$, and these tuples contribute $O(n^{g-u})=O(\frac1n)$. So all factorial moments tend to those of a Poisson
variable, and $\PP(Z>0)\to1-e^{-\lambda_M}$.

A good pair without points inside is a partial occurrence, and good pairs with $a,b\le M$ and with points inside have expected
number $O(\frac1n)$. So $Q_M\to1-e^{-\lambda_M}$. And $p_n(m)$ is at most $Q_M$ plus the sum of all $2^{-ab}$ with $a>M$ or $b>M$. For
$M\to\infty$ we get $p_n(m)\to1-e^{-\lambda}$ with $\lambda=\sum_{a,b\ge1}2^{-ab}=\sum_{a\ge1}\frac1{2^a-1}=1.60669\dots$, the
Erd\H os-Borwein constant.\qed

\section{Proof of Theorem~\ref{thm:intervals}}

(a) If $m\le p$ have the same length, then $m=(\pi,S)$ and $p=(\pi,P)$ with $S\subseteq P$, and $[m,p]$ is the Boolean lattice of
the sets between $S$ and $P$. There are $n!\,3^{(n+1)^2}$ such pairs. Now let $m$ have the length $n-d$ with $d\ge1$. Fix $\pi$ and the
positions of an occurrence, and let $w_{ij}$ be the number of boxes in $R(i,j)$. There are at most $\prod_{i,j}(2^{w_{ij}}+1)$ pairs
$(S,P)$, because only a completely shaded area leaves a choice for $S$. The factor is $3$ if $w_{ij}=1$, and at most
$5^{w_{ij}/2}=3^{w_{ij}}(\sqrt5/3)^{w_{ij}}$ if $w_{ij}\ge2$. The $n-d+1$ columns of $m$ have sizes with the sum $n+1$. At most $n-d$
of them have size $1$, so at least $d+1$ of the $n+1$ columns of $p$ belong to larger ones. There are $n!\binom nd$ choices of $\pi$
and the positions. So the number of pairs in which $m$ is shorter than $p$ is at most
\[
  n!\,3^{(n+1)^2}\sum_{d\ge1}\binom nd\Bigl(\frac{\sqrt5}3\Bigr)^{(d+1)(n+1)}=n!\,3^{(n+1)^2}\cdot O\bigl(n(5/9)^n\bigr).
\]

(b) Let $m=(\sigma,S)$ have length $k$. If $k\le2$, then no box is shaded by Corollary~\ref{cor:count} and
Theorem~\ref{thm:one}, and we replace $m$ by a longer pattern without shaded boxes that contains it. So let $k\ge3$. A permutation
cannot be a direct sum and a skew sum of shorter permutations at the same time. By symmetry we can assume that $\sigma$ is not a
direct sum, which means that no proper initial part of $\sigma$ consists of the smallest values. Let $m\oplus m$ be the mesh pattern
that consists of two copies of $m$, the second one to the upper right of the first. Since no box at the border of $m$ is shaded,
there are no other shaded boxes in $m\oplus m$. So its graph consists of two copies of $G(S)$, and $p_n(m\oplus m)\to1$ by
Theorem~\ref{thm:main}. The interval $[m,m\oplus m]$ is strongly disconnected by \cite[Lemma 5.4]{SU}. This means that the open
interval has at least two components with more than one element. (For $21$ without shaded boxes it has only two elements, so $k\ge3$
is needed.) By \cite[Lemma 2.3 and Corollary 2.4]{SU} no interval that contains $m$ and $m\oplus m$ is shellable. So for almost all
$p$ the interval $[m,p]$ is not shellable.\qed

\section{Programs}

The proofs do not use a computer. Two Python programs without common code, \file{verify.py} and \file{second\_check.py}, test the
theorems in small cases: Theorem~\ref{thm:counter} from the definition, Theorem~\ref{thm:main} with two methods for all patterns of
length at most $4$, Theorem~\ref{thm:one} with exact values and simulations, and Theorem~\ref{thm:intervals} with the numbers of pairs
for small $n$ and with some intervals $[m,m\oplus m]$.

\section{Questions}

(1) Does $p_n(m)$ converge for every $m$ in case (b) of Theorem~\ref{thm:main}? Which numbers are limits?

(2) If every box is shaded with a fixed probability $\rho$, $0<\rho<1$, then Theorem~\ref{thm:main} holds with the same proof, and
the limit in Theorem~\ref{thm:counter} is $\rho$. For $\rho=1$ this is the question of Govc and Smith for random permutations, where long
areas cost nothing. Is there a similar criterion? Even the existence of limits is not clear in general. Containment of a mesh
pattern in a permutation can be expressed by a first-order sentence about two linear orders \cite[Proposition~9 in the arXiv
version]{ABF}, and Foy and Woods \cite{FW} found a sentence of this kind whose probability does not converge (quoted from
\cite{MSV}).

(3) What proportion of the intervals $[m,p]$ is shellable for the other fixed $m$, or among all pairs $m\le p$ such that $p$ has
length $n$ and $m$ is shorter than $p$?

\section*{Acknowledgments}

The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}